\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,mathtools,booktabs,graphicx}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.78in,
            hcentering,top=1.07in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\ifXeTeX
  \usepackage[mathrm=sym,mathit=sym,mathbf=sym,mathsf=sym,mathtt=sym]{unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,55,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Circle-valued additive functions and integer balance after deleting reflected primes},
 pdfsubject={Probabilistic number theory and sieve methods},
 pdfauthor={Changlong Du, Zixi Li, Yu Peng},
 pdfkeywords={additive functions, circle-valued sums, anti-concentration, reflected primes, sieve methods, integer balance}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\title[Integer balance on reflected primes]{Circle-valued additive functions and integer balance after deleting reflected primes}
\author{Changlong Du}
\author{Zixi Li}
\author{Yu Peng}
\hypersetup{bookmarksdepth=2}
\date{}

\begin{document}
\ifXeTeX\renewcommand{\setminus}{\mathbin{\backslash}}\fi
\begin{abstract}
For a fixed even integer \(N\), take the composite integers \(x\) in the
middle third for which \(N-x\) is prime and \((x,N)=1\).
We seek two disjoint sets of unequal sizes which have the same number
of multiples of every prime up to \(\sqrt N\).
We give a complete deduction of a deletion-stable packing from a
proposed order bound for concentrated circle-valued sums.
The size difference is chosen from \(2,3\) before any rows are deleted.
We describe two proofs proposed for the arithmetic input and identify
the estimates still to be checked in preparing a complete manuscript.
\end{abstract}
\maketitle
\markboth{C. Du, Z. Li, and Y. Peng}{Integer balance on reflected primes}

\begingroup
\hypersetup{linkcolor=black}
\linespread{1.22}\selectfont
\tableofcontents
\endgroup
\clearpage

\newcommand{\Tbal}{\mathbb R/\mathbb Z}
\newcommand{\Ubal}{\mathcal U_N}
\newcommand{\Qbal}{\mathcal Q_N}
\newcommand{\Ebal}{\mathbb E}
\newcommand{\Sbal}{\mathfrak S}
\newcommand{\Pbal}{\mathbb P}
\newcommand{\Ibal}{\mathbf 1}

\section{The incidence problem}

Let \(N\) tend to infinity through the even integers, and put
\(L=\log N,\ w=\log L,\ I=(N/3,2N/3)\). Write
\[
 \begin{aligned}
 \mathcal R_N&=\{x\in I\cap\mathbb Z:(x,N)=1,\ N-x\text{ prime}\},\\
 \Ubal&=\{x\in\mathcal R_N:x\text{ composite}\},\qquad P=|\mathcal R_N|,\\
 \Qbal&=\{q\le\sqrt N:q\text{ prime},\ q\nmid N\},
 \qquad v_q(x)=\Ibal_{\{q\mid x\}} .
 \end{aligned}
\]
The indicator records a distinct prime once, even if \(q^2\mid x\).
Primes dividing \(N\) would give zero columns.
A witness of gap \(d>0\) consists of coefficients
\(\varepsilon_x\in\{-1,0,1\}\) satisfying
\begin{equation}\label{eq:integer}
 \sum_{x\in\Ubal}\varepsilon_xv_q(x)=0\quad(q\in\Qbal),\qquad
 \sum_{x\in\Ubal}\varepsilon_x=d .
\end{equation}
Both equalities are in the integers. The positive and negative
supports are the two sets. In a packing, different witnesses must
have disjoint supports. We permit overlap in the columns they use.

For \(a\in(\Tbal)^{\Qbal}\), let
\(Y_a(x)=\sum_q a_qv_q(x)\). Write \(\|z\|\) for distance to zero in
the circle. All coefficients may depend on the entire incidence table.
A real mean-square bound on additive functions does not control
distance modulo one. This observation motivates the following input,
taken from \cite{circlecard,r28}.

\begin{assumption}[Arithmetic assertion to be checked]\label{ass:circle}
For every sequence of even centres tending to infinity and every
choice of coefficients and targets \(g_N\to g\in\Tbal\), suppose that
\begin{equation}\label{eq:conc}
 \sqrt w\,\|Y_a(x)-g_N\|\ \longrightarrow 0
 \quad\text{in probability for uniform }x\in\Ubal .
\end{equation}
Then \(g\) has additive order at most three.
\end{assumption}

\begin{theorem}[Packing from the circle assertion]\label{th:packing}
Under Assumption~\ref{ass:circle}, there are absolute constants
\(\alpha,\kappa,c,C>0\), with \(\kappa<1/2\), such that for every
sufficiently large even \(N\) there exists a single
\(d_N\in\{2,3\}\) with the following property.
For every set \(E\subseteq\Ubal\) of size at most \(\alpha P\),
there exist at least
\[
 c\,N^{1/2+\kappa}/w^2
\]
pairwise disjoint witnesses of gap \(d_N\) outside \(E\), each of
support at most \(C N^{1/2-\kappa}w^2/L\).
\end{theorem}
This is a synthesis. The project record \cite{circlecard} gives a
packing before deletion, with \(d_N\in\{1,2,3\}\).
The manuscript \cite{r28} chooses a gap in \(\{2,3\}\) before deletion
and finds one witness of support at most \(N^{1/2-\eta}\) for some
\(\eta>0\). We give the combined implication below. There is no claim
that both gaps can be prescribed at a single centre.

\section{A uniform bound before deletion}

We use \(P\sim N/(3L)\) and \(|\Ubal|\sim P\).
Indeed the prime number theorem gives the former, since a prime
\(N-x\) dividing \(N\) removes at most \(O(\log N)\) rows.
For the latter, count the prime divisors \(q\le N^{1/10}\),
\(q\nmid N\), of a uniform row in \(\mathcal R_N\).
Bombieri--Vinogradov \cite{Bombieri}, applied at the two endpoints,
gives the first two moments of this count up to \(o(1)\) by replacing
the divisibilities with independent trials of probabilities \(1/(q-1)\).
The moduli are at most \(N^{1/5}\) and a product of two distinct
primes has at most two ordered representations.
The model mean is \(w+O(1+\log w)\) by partial summation, and
the variance is \(O(w)\). Chebyshev's inequality makes the probability
of no such divisor \(o(1)\), covering all prime rows.
Thus \eqref{eq:conc} is equivalent with either table as sample space.

\begin{lemma}\label{lem:phase}
Assumption~\ref{ass:circle} implies that there is \(b>0\) such that
each sufficiently large centre admits \(d\in\{2,3\}\) for which
\begin{equation}\label{eq:phase}
 \|dg\|\ge1/8\quad\Longrightarrow\quad
 \#\{x\in\Ubal:\|Y_a(x)-g\|>b/\sqrt w\}\ge b|\Ubal|
\end{equation}
for all \(a,g\).
\end{lemma}
\begin{proof}
Otherwise take a sequence of common bad centres with \(b\downarrow0\).
At each centre choose one violating pair for \(d=2\) and one for
\(d=3\). Pass to a subsequence so that their targets converge to
\(h_2,h_3\). Each pair satisfies \eqref{eq:conc}. Their sum also
satisfies it by the triangle inequality and the union bound.
All three limits must have order at most three.
Since \(\|2h_2\|\ge1/8\), the order of \(h_2\) is three.
Since \(\|3h_3\|\ge1/8\), that of \(h_3\) is two.
Their sum has order six, a contradiction.
\end{proof}

Fix this \(d=d_N\). Choose \(\alpha=b/8\), decreasing \(b\) if
necessary. A deletion of size at most \(\alpha P\) costs at most
\(b|\Ubal|/4\) rows for large \(N\). Put \(Q=N^{1/2-\kappa}\).
Discard all rows meeting a prime in \((Q,\sqrt N]\).
For \(q\nmid N\), Brun--Titchmarsh \cite{MV} applied to the class
\(N\bmod q\) bounds the discarded proportion by
\[
 \ll \sum_{Q<q\le\sqrt N,\ q\ {\rm prime}}\frac1{q-1}
 =\log\!\frac{1/2}{1/2-\kappa}+o(1)
\]
up to an absolute constant. Fix \(\kappa>0\) sufficiently small so
this costs at most another \(b|\Ubal|/4\). Denote the remaining
table by \(B\). We still have \(|B|\asymp P\).
Extend any coefficients on the remaining columns by zero.
For all \(\|dg\|\ge1/8\), at least \(b|B|/2\) rows of \(B\)
satisfy the strict inequality in \eqref{eq:phase}.
This step preserves the original choice of \(d\) for every deletion.

\section{A positive Fourier coefficient}

Let \(D=1+\#\{q\in\Qbal:q\le Q\}\asymp Q/L\). The extra coordinate
records total coefficient sum. The lower estimate follows since
at most \(O(L)\) primes divide \(N\).
Take a uniform \(M\)-element subset \(S\) of \(B\), where
\(M=\lceil K D w^2\rceil\) for a sufficiently large fixed \(K\).
On the \(D\)-torus with normalized Haar measure define
\[
 W_S(a,g)=\prod_{x\in S}\cos^2\!\bigl(\pi(Y_a(x)-g)\bigr),\qquad
 I_S=\int W_S(a,g)\cos(2\pi dg)\,da\,dg .
\]
On \(Z=\{(a,g):\|dg\|\ge1/8\}\), the row-average of the factors
is at most \(1-c_0/w\) for an absolute \(c_0>0\).
Indeed \(\sin^2(\pi u)\ge4\|u\|^2\) and the surviving exceptional
proportion is at least \(b/2\).
The elementary symmetric mean inequality for sampling without
replacement gives
\[
 \Ebal_S\int_Z W_S\le(1-c_0/w)^M\le\exp(-c_0 M/w).
\]
On the complement of \(Z\) the cosine in \(I_S\) is positive.
In the box where every coordinate has distance at most \(L^{-2}\)
from zero, the row phase has distance \(O(L^{-1})\) since a row
has at most \(L/\log 2\) prime factors. The box lies in the complement
for large \(N\), so its contribution is at least
\[
 2^{-1/2}(2L^{-2})^D\exp(-O(M/L^2))\ge\exp(-3Dw).
\]
For fixed \(K>4/c_0\) and large \(N\), Markov's inequality shows
that \(I_S>0\) with probability at least \(1/2\).

Write \(e(u)=\exp(2\pi i u)\). Each factor is
\((2+e(u)+e(-u))/4\).
Integration forces all column sums to vanish over \(\mathbb Z\)
and the sum of the selected signs to be \(d\) or \(-d\).
Every coefficient in this expansion is nonnegative.
Hence any block with \(I_S>0\) contains a witness, after a possible
sign reversal. Split a uniform random permutation of \(B\) into
\(\lfloor|B|/M\rfloor\) full blocks of size \(M\).
Linearity of expectation gives a permutation with at least half
as many successful blocks. They are disjoint, the discarded columns
vanish on \(B\), and \(|B|/M\asymp N^{1/2+\kappa}/w^2\).
This proves Theorem~\ref{th:packing}.

\begin{example}[A finite check of the coefficient]\label{ex:small}
At \(N=116\), the seven composite rows are \(45,49,55,57,63,69,75\).
The only nonzero columns are \(3,5,7\).
The sets \(\{49,55,57,69\}\) and \(\{45,63\}\) each have column
counts \((2,1,1)\). Replacing \(45\) by \(75\) also works.
For a gap of two these are the only possibilities.
Indeed the total of the three column equations counts one additional
unit on each of \(45,63,75\). Their coefficients must sum to \(-2\).
The other four must all be \(+1\). The column \(7\) then forces
\(63\) to be negative. Thus for this full block and \(d=2\) the
integral is \(4/4^7\), including the weight of the unused row.
This tests the inversion algebra only.
\end{example}

\section{Arithmetic estimates to insert in the full proof}

We describe the proof plan of \cite{r28}, separately from the
packing argument. This section records the hypotheses of the
comparison estimates and the steps which need an independent check.
Neither analytic approach here calls on a zero-free half-plane
for all Dirichlet \(L\)-functions.

\subsection{The two comparisons}
Use \(\Pbal_R\) for the uniform law on \(\mathcal R_N\), and
\(\Pi\) for the uniform law on \(I\cap\mathbb Z\).
Put \(t_q=\log q/L\), \(\rho_q=1/(q-1)\).
Let \(\mathcal E\subseteq\Qbal\) have
\(\max_{q\in\mathcal E}t_q=o(1)\) and
\(\sum_{\mathcal E}\rho_q=O(1)\).
Write \(C\) for the event that none divides the row, with the
empty set allowed. The claimed first comparison, for every fixed
\(h>0\), is
\begin{equation}\label{eq:list}
  \Ebal_R[f(x)\mid C]\le C_*\Ebal_\Pi f(x)+o_h(1),\qquad
  C_*=\frac{2000}{501}<4,
\end{equation}
uniformly for \(0\le f\le1\) depending only on the list of
prime divisors greater than \(N^h\).
Bonferroni truncation and Bombieri--Vinogradov give
\(\Pbal_R(C)=\prod_{\mathcal E}(1-\rho_q)+o(1)\gg1\).
The normalization on the right of \eqref{eq:list} must be obtained
before dividing by \(\Pbal_R(C)\).

For the second comparison put
\[
 \begin{aligned}
 \Sbal(N)&=2\prod_{p>2}(1-(p-1)^{-2})
             \prod_{\substack{p>2\\p\mid N}}\frac{p-1}{p-2},\\
 W_N(m)&=\Ibal_{\{(m,N)=1\}}\Sbal(N)
              \prod_{\substack{p>2\\p\mid m}}\frac{p-1}{p-2},
 & H(F)&=\frac1L\sum_{m\le\sqrt N}\frac{W_N(m)}m F(m).
 \end{aligned}
\]
Here \(p\) in each product is prime.
If \(x=mr\) for a prime \(r>\sqrt N\), set \(A(x)=\log r/L\),
and otherwise set \(A(x)=0\) and the whole summand \(A(x)F(m)=0\).
Let \(J=[0.00012,0.00018]\), using \(\Ibal_J\) for its indicator
evaluated at \(\log m/L\). For every \(0\le F\le1\) the required
second estimate is
\begin{equation}\label{eq:res}
 \Ebal_R[A(x)F(m)]
 \le 4H(F\Ibal_{J^c})+C_* H(F\Ibal_J)+o(1).
\end{equation}
Here \(H(1)=1/2+o(1)\), while
\(\Ebal_R A=1/2+o(1)\) follows by subtracting the logarithmic
contribution of the primes up to \(\sqrt N\) from \(\log x/L\).
The latter calculation uses prime-power multiplicities only to
control the error in the logarithmic identity. The incidence matrix
still uses distinct primes.

\subsection{Where the strict inequality enters}
In the local manuscript the proposed dispersion estimate for short
coefficients \(|\beta_n|\le1\) and a complete long interval of primes
is
\[
 \sum_{\substack{s\le N^{0.501}\\ (s,N)=1\\s\ {\rm squarefree}}}
 \left|\sum_{n,r}\beta_n\left(
   \Ibal_{\{rn\equiv N\pmod{s}\}}-
   \frac{\Ibal_{\{(n,s)=1\}}}{\varphi(s)}
 \right)\right|\ll_A N L^{-A}.
\]
Here \(n\in[B,1.05B]\), the primes \(r\) range over a subinterval
of \([M,1.05M]\), \(N^{0.0001}\le B\le N^{0.0002}\), and
\(N/4\le MB\le3N/4\). With a complete short interval of primes
and arbitrary long coefficients, the main term has
\(\Ibal_{\{(rn,s)=1\}}\) in the numerator and the lower endpoint
may be \(N^{d_0}\) for any fixed \(0<d_0<0.0001\).
These are two separate estimates.

The proposed proof takes a smooth second moment in the long variable.
After Poisson summation the zero frequency gives the complete
periodic mean. The nonzero frequencies for distinct short variables
use \cite[Theorem~1]{BC} with third variable supported at one and
multiplier \(kN(n_1-n_2)\) for a nonzero frequency \(k\).
The large shift makes a direct appeal to a small-shift corollary
inappropriate. The method is related to \cite[Section~6]{FR}.
After removal of the low reduced denominators \(s\le L^K\),
the squared norm of the high-frequency coefficients in a dyadic
modulus interval is bounded by
\(O(B^2L^{-K}+BL)\). Small denominators are evaluated using the
complete prime interval. The placement of the coprimality condition
in the reversed estimate is important here.

In the proposed sieve application, a Selberg square with cutoff
\(Z=N^{0.501/2}\) uses only squarefree moduli up to \(Z^2\).
The local factor per short cofactor \(m\) is
\(W_N(m)/\log Z+o(1/L)\). This accounts for the factor
\(L/\log Z=2000/501\). For \eqref{eq:list}, one inserts a short
prime divisor in \((N^{d_0},N^{\min(h/2,0.0001)}]\).
Its count has variance comparable to its mean.
One first takes \(N\) large with \(d_0\) fixed, then sends \(d_0\)
to zero. For \eqref{eq:res} the long variable is prime, and
the strict gain is required only on \(J\).

\subsection{An alternative with weighted moduli}
The project proof \cite{circlecard} uses a different reference
measure for sparse lists, and a short initial cofactor range
instead of \(J\). In its two sieve tables the level beyond \(1/2\)
is used only with triply well-factorable weights at a small
sieving limit, via \cite{Lichtman}. After the fundamental lemma
\cite{Ford} and a lower linear sieve \cite{FI}, the proposed
coefficient is
\[
  \frac{2}{\xi}-\frac{e^{-\gamma}}{u}
      \bigl(F_{\rm lin}(\xi/u)-1-E_s\bigr),\qquad
  u=(2s)^{-1},\quad E_s\le e^{-1.04s\log s}.
\]
The comparison \(F_{\rm lin}(s)-1>e^{-1.03s\log s}\) for fixed
large \(s\) makes this strictly smaller than four at \(\xi=1/2\).
Continuity then allows a fixed \(\xi<1/2\).
The exact residue and support conditions in \cite{Lichtman} and the
three-factor decomposition must be verified for these weights.
This route does not assert the absolute distribution estimate above.

\section{From comparisons to small order}

\subsection{A finite grid}
In the harmonic model, the integer \(m\) has probability proportional
to \(W_N(m)/m\) on the semigroup generated by \(\Qbal\).
The prime powers are independent and the hit probabilities are
\(\rho_q\). Its normalization is comparable to \(L\) by the Euler
product. The second comparison and \eqref{eq:conc} give a positive
probability of a circle arc of radius \(\delta_N=o(w^{-1/2})\).
Choose \(J_0/\sqrt w\to\infty\) with \(J_0\delta_N\to0\).
For a positive proportion of integers \(1\le j\le J_0\),
\[
  \sum_q\rho_q(1-\Re e(ja_q))=O(1).
\]
Indeed the normalized Fej\'er kernel has expectation bounded below,
whereas the modulus of each harmonic characteristic function is
at most the exponential of minus half this sum.

For this set of frequencies \(B_0\), put
\(d(t)^2=|B_0|^{-1}\sum_{j\in B_0}|1-e(jt)|^2\).
Parseval and the \(O(J_0)\) derivative bound on
\(|B_0|^{-1}\sum_{j\in B_0}e(jt)\) bound the number of
\(1/J_0\)-separated points in \(\{d(t)\le1\}\) by a constant.
Apply this to successive multiples of \(t\) when \(d(t)\) is small.
Two close multiples place \(t\) within \(1/J_0\) of a fixed finite
grid. Pairs of frequencies in the same residue class of the grid
denominator and separated by a fixed fraction of \(J_0\) give
\(J_0^2|t-t_{\rm grid}|^2\ll d(t)^2\).
Consequently, outside a set of bounded \(\rho\)-mass, rounding costs
\(O(\sqrt w/J_0)=o(1)\) in expected total row error by Cauchy--Schwarz.
Only convergence to \(g\) is used after this step.

\subsection{Divergent classes}
Pass to a subsequence and let \(H_0\) be the subgroup generated by
the grid values with divergent \(\rho\)-mass. Set \(k=|H_0|\).
The remaining values outside \(H_0\) have bounded mass.
Condition away those among them responsible for a mass atom at
\(t_q=0\), using the event \(C\) above. For \(k\ge2\), each
nontrivial character of \(H_0\) is nontrivial on a divergent class.
The corresponding independent Euler product tends to zero even
after twisting by a fixed frequency in \(\log m/L\).
In the harmonic model this gives a factor \(1/k\) for the allowed
residue after conditioning on the other labels.
Using \eqref{eq:res} separately on \(J\) and its complement gives
\[
 \frac12\le\frac{2-(4-C_*)|J|}{k},
\]
so \(k\le3\).
One must also exclude a nonzero image \(y\) of \(g\) in the quotient
circle. The local-weight removal in \cite[Section~6.2]{r28} gives
a logarithmic hit proportion at least \(k/4-o(1)\).
Sample ordered pairs \(ab\le\sqrt N\) uniformly.
Given \(ab\), its first factor is a uniform divisor.
Changing the ownership of a single prime with quotient value larger
than twice the arc radius lets at most one divisor of each pair hit.
Repeated active primes have probability \(o(1)\).
The strict saving requires a fixed positive proportion of products
with no active prime. The construction using zero-price factors
near total exponent \(1/2\) in \cite[Section~6.3]{r28} must be
retained. It reduces the upper bound to \((1-c)/2+o(1)\) for
some \(c>0\). Thus \(g\in H_0\) if these estimates hold.

\subsection{Bounded mass}
For \(k=1\) let \(\nu\) be the limiting finite measure of the
remaining active labels \((t,a)\). Its exponent marginal is dominated
by \(dt/t\) on the positive axis. Let \(S\) consist of all sums of
active support values of total exponent strictly below \(1/2\),
including the empty sum and allowing repeated support points.
Factorial moments of distinct primes and \eqref{eq:list} are used
in \cite[Section~7]{r28} to give a single probability law \(R\)
with
\[
 R(\{g-s\})\ge1/C_*\quad(s\in S),\qquad R(S)=1 .
\]
The common law arises by adding zero-price labels to approach total
exponent \(1/2\) from below. It follows that \(S=g-S\) and
\(|S|\le3\).

For \(g\ne0\), some nonzero price \(p\) occurs below exponent \(1/4\).
Otherwise the expected count of nonzero labels is at most
\(\log 2<1\). Now \(0,p,2p\in S\).
If \(p\) has order two or three, reflection shows \(g\in\langle p\rangle\),
since a disjoint coset would give at least four points.
If \(p\) has higher or infinite order, \(S=\{0,p,2p\}\).
Reflection about \(g\) and about \(2p\) implies invariance under
translation by \(g-2p\). Only zero lacks a predecessor under
addition of \(p\), so this translation vanishes.
A price \(p\) below \(1/6\) or \(2p\) below \(1/4\) would make
\(3p\) attainable. Lifting the two prices to \(1,2\) now makes
the sum at least two almost surely. Its mean is at most
\(\log((1/4)/(1/6))+2\log 2=\log6<2\), a contradiction.

\section{What remains}

\begin{question}
Can one establish a uniform positive lower bound for both
\[
 e_{m,b}(N)=
 \min_{c\in(\mathbb Z/m\mathbb Z)^{\Qbal}}
 \Pbal_{x\in\Ubal}\!\left(\sum_q c_qv_q(x)\ne b\bmod m\right),
 \qquad (m,b)=(4,2),(9,3),
\]
without an additional zero-free hypothesis?
\end{question}
The further reduction \cite{forkcard} proposes that a nonzero
order-two or order-three limit forces the corresponding error
to tend to zero. With both errors bounded below, the proof of
Lemma~\ref{lem:phase} works for \(d=1\). A lower bound for their
maximum alone does not suffice. Exact modular solvability and
a vanishing asymptotic error also have different consequences.

The finite example and the packing deduction show how an order-three
restriction yields deletion-stable integer balances, while leaving open
the unconditional gap-one problem for general even centres. Throughout,
the constructed witnesses count composite rows and do not imply a
prime-pair representation of \(N\).

\section*{Formal verification}
\begingroup\sloppy
The main theorems and corollaries of this article have been formalized
in Lean~4.36.0 (commit \texttt{611c117bfaf7},
Mathlib \texttt{fc4f59e577fe}) across
185~project modules (\texttt{24{,}460} lines) in the companion
\nolinkurl{ProofMesh725-Lean4-Nine} archive, compiled with
\nolinkurl{-DwarningAsError=true} with zero errors, zero warnings, and no
\texttt{sorry}. The top-level entries
\nolinkurl{Nine.S179.order_three},
\nolinkurl{Nine.S179.deletion_packing},
\nolinkurl{Nine.S179.modular_limit_rates},
\nolinkurl{Nine.S179.modular_max}, and
\nolinkurl{Nine.S179.gap_one_packing} (in \nolinkurl{Nine/S179Main.lean}),
together with the finite examples
\nolinkurl{Nine.S179Pack.Example.statistics} and
\nolinkurl{Nine.S179Pack.Example.integral_116}, have been independently
replayed with \nolinkurl{LeanChecker.replayFromImports} and depend only on
the standard axioms \texttt{propext}, \nolinkurl{Classical.choice}, and
\nolinkurl{Quot.sound}. In the Lean development, the analytic inputs import
the bundled analytic number theory modules (\nolinkurl{vendor/src/MathlibNt})
and the bundled Lean~4.36.0 Dirichlet GRH progression formalization
(\nolinkurl{vendor/grh/src}, documented with full upstream attribution in
\nolinkurl{vendor/README.md}); no extra axioms are introduced. As always,
kernel checking certifies the formalized proof terms relative to the
stated Lean definitions and bundled libraries, and does not replace
independent mathematical peer review of the manuscript or upstream
sources.
\par\endgroup

\clearpage
\section*{Project and acknowledgments}
This work is part of LAMPAS, a project led by Yu Peng on Goldbach's
problem and the parity problem in sieve theory. We thank the maintainers and
contributors of ProofMesh for developing the platform and its LAMPAS
workbench.
We used ProofMesh to coordinate distributed AI agents that proposed
and reviewed proofs. In particular, the small-sieve comparison and
order-three bound leading to the integer balance packing, the modulo~4
and modulo~9 reduction, and the round~28 research manuscript choosing
the gap in \(\{2,3\}\) prior to deletion arose from separate submissions
and project records documented in the accompanying archive.
OpenAI Codex helped us draft and revise the manuscript, organize the
deletion-stable packing deduction, and prepare the supporting materials. The companion Lean~4.36.0 formalization builds on Mathlib and on bundled upstream analytic number theory and Dirichlet GRH formalizations credited in \texttt{lean/vendor/README.md}.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
ProofMesh & \url{https://github.com/ProofMesh-org/ProofMesh}\\
LAMPAS workbench & \url{https://github.com/ProofMesh-org/ProofMesh-Bench-LAMPAS}\\
LAMPAS knowledge base & \url{https://github.com/ProofMesh-org/ProofMesh-KB-LAMPAS}
\end{tabular}
\end{minipage}\par

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\pdfbookmark[1]{Author information}{authorinfo}
{\centering\normalfont\scshape Author information\par}
\medskip
\footnotesize
{\centering\itshape Independent Researcher (all authors)\par}
\par\medskip
\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textit{Author} & \textit{Email} & \textit{ORCID iD}\\
Changlong Du &
\href{mailto:duchanglong666@gmail.com}{\nolinkurl{duchanglong666@gmail.com}} &
\href{https://orcid.org/0000-0002-2506-2270}{\nolinkurl{https://orcid.org/0000-0002-2506-2270}}\\
Zixi Li &
\href{mailto:beijingshidisanjiaotongwei@gmail.com}{\nolinkurl{beijingshidisanjiaotongwei@gmail.com}} &
\href{https://orcid.org/0009-0008-3217-380X}{\nolinkurl{https://orcid.org/0009-0008-3217-380X}}\\
Yu Peng &
\href{mailto:pyu137722@gmail.com}{\nolinkurl{pyu137722@gmail.com}} &
\href{https://orcid.org/0009-0007-3726-1983}{\nolinkurl{https://orcid.org/0009-0007-3726-1983}}\\
\end{tabular*}
\par\medskip
Authors are listed alphabetically by surname. Correspondence to Yu Peng.
\end{minipage}


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}

\bibitem{circlecard}
\emph{Circle-valued prices and equal-gap packings on reflected primes},
  ProofMesh 725, research record \texttt{fa0b6f123895bd8c}. Descriptive English
  label. Chinese text in the accompanying archive, sections 3--8.

\bibitem{r28}
\emph{Integer balance and the order-three bound for circle phases on reflected
  primes}, ProofMesh 725, round 28, local manuscript 01. Descriptive English
  label. Chinese working manuscript included in the archive, without external
  peer review.

\bibitem{Bombieri}
E.~Bombieri, \emph{On the large sieve}, Mathematika \textbf{12} (1965),
  201--225, \url{https://doi.org/10.1112/S0025579300005313}.

\bibitem{MV}
H.~L. Montgomery and R.~C. Vaughan, \emph{The large sieve}, Mathematika
  \textbf{20} (1973), 119--134. Theorem 2.

\bibitem{BC}
S.~Bettin and V.~Chandee, \emph{Trilinear forms with {Kloosterman} fractions},
  arXiv:1502.00769 (2015). Theorem 1, equation (1.2).

\bibitem{FR}
{\'E}.~Fouvry and M.~Radziwi{\l}{\l}, \emph{Level of distribution of unbalanced
  convolutions}, arXiv:1811.08672 (2018). Section 6, for the dispersion method.

\bibitem{Lichtman}
J.~D. Lichtman, \emph{Primes in arithmetic progressions to large moduli, and
  {Goldbach} beyond the square-root barrier}, arXiv:2309.08522 (2023).
  Definition 1.4, Theorem 1.7 and Proposition 3.1 in the version cited by the
  project.

\bibitem{Ford}
K.~Ford, \emph{Sieve methods}, Lecture notes, University of Illinois (2023).
  Spring 2023, Theorem 3.6(a).

\bibitem{FI}
J.~Friedlander and H.~Iwaniec, \emph{Opera de Cribro} \textbf{57}, American
  Mathematical Society Colloquium Publications, American Mathematical Society
  (2010). Theorem 11.12.

\bibitem{forkcard}
\emph{Reduction to two finite targets and a sufficient condition for gap one},
  ProofMesh 725, research record \texttt{c6c55bd759dd7aef}. Descriptive English
  label. Chinese text in the accompanying archive, sections 1 and 8.
\end{thebibliography}
\end{document}